\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks,bookmarks=false]{hyperref}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Pic}{\operatorname{Pic}}
\date{29 December 2026}
\author{Pengcheng Chen}
\title{Relative units of normalized polynomial base changes}
\begin{document}
\maketitle
\begin{abstract}
Let a finite cover of the complex line split completely at infinity.
Polynomial base change preserves the units of the pullback order.
After normalization the units modulo the old normalized units form
a cyclic group whose order divides the degree of the substitution.
We characterize each divisor of this order by an outer power and a
principal divisor condition, or an outer Chebyshev polynomial and a
quadratic subfield condition. For a fixed cover, the possible orders
are unbounded precisely when the lower field contains a quadratic
extension branched at two finite values. We compute the order of the
difference of the points at infinity after normalizing a nodal quadratic
pullback. For two families of cubic orders the full quotient of
normalized units by order units is cyclic of order eight and two,
respectively, under every nonconstant polynomial substitution.
\end{abstract}


\section{The two unit quotients}

Consider $Y^2=S^2-1$. The unit $S+Y$ generates the units modulo
constants. Under $S=2T^2-1$ the pullback acquires a node. On its
normalization $W=Y/(2T)$ satisfies $W^2=T^2-1$ and
$S+Y=(T+W)^2$. The new square root separates the two branches at
the node. This raises a question for arbitrary finite covers. Which
polynomial substitutions introduce units on the normalization, and
how large can the resulting group be?

Let $k=\C(S)$ and let $K/k$ be a field extension of degree $d\ge2$.
On the smooth projective curve $X$ of $K$, suppose that $S$ has
$d$ distinct simple poles $P_1,\ldots,P_d$. Write $X^\circ$ for their
complement. Let $A_0\subset K$ be a $\C[S]$-order, finite over
$\C[S]$ with fraction field $K$, and let $B_0$ be its integral
closure. Thus $B_0=\mathcal O(X^\circ)$. Set
\[
 S=P(T),\qquad m=\deg P\ge1,\qquad E=\C(T),\qquad F=KE
\]
in a common algebraic closure of $k$. Put
$A=A_0\otimes_{\C[S]}\C[T]$, and let $B$ be the integral closure
of $\C[T]$ in $F$. Write $\operatorname{div}_{\rm fin}$ for restriction
of a divisor to $X^\circ$. We use the convention
\[
 T_q((u+u^{-1})/2)=(u^q+u^{-q})/2,\qquad U_{q-1}=T'_q/q .
\]

\begin{theorem}\label{main}
The natural map $A\to F$ is injective. We have $A^\times=A_0^\times$ and an exact sequence
\begin{equation}\label{seq}
 1\longrightarrow B_0^\times/A_0^\times
 \longrightarrow B^\times/A^\times
 \longrightarrow U=B^\times/B_0^\times\longrightarrow1 .
\end{equation}
The group $U$ is cyclic of order $h\mid m$. For an integer $q>1$,
$q\mid h$ if and only if one of the following holds, with
$a,b\in\C$, $c\in\C^\times$ and $Z\in\C[T]$.
\begin{enumerate}
\item[\rm (P)] $P-a=c Z^q$ and for some $g\in K^\times$,
$\operatorname{div}_{\rm fin}(S-a)=q\operatorname{div}_{\rm fin}(g)$.
Then $q\mid d$.
\item[\rm (C)] $q\ge3$, $P=b+cT_q(Z)$ and $s^2-1$ is a square in $K$,
where $s=(S-b)/c$. Then $2\mid d$.
\end{enumerate}
\end{theorem}
Thus the old normalization index, if finite, is multiplied by $h$.
The criterion for $h$ itself requires no finiteness assumption on
that index. Neither $E/k$ nor $K/k$ is required to be Galois.
Section~\ref{sec:proof} descends a cyclic intermediate extension of
$F/K$ to an outer factor of $P$. Section~\ref{sec:range} determines
the possible orders for fixed $K/k$. Section~\ref{sec:node} treats
quadratic covers. Theorem~\ref{cubics} computes the middle group in
\eqref{seq} for two families in which the right-hand group vanishes.

\paragraph{Relation to earlier results.}
Koll\'ar's theorem on affine lines on Pell surfaces
\cite[Theorem 2 and paragraph 31]{Ko} treats polynomial substitution
in the quadratic order. His fundamental-index criterion and
surjectivity for the original fiber product
\cite[Lemma 35, Theorem 36 and Proposition 37]{Ko} also give a
topological route to the order assertion below. Normalization may
separate branches, as in the opening example and \cite[(28.5)]{Ko}.

For squarefree $D$ of degree $2d_0$, Barroero, Capuano and Zannier
\cite[Theorems 1.4 and 6.2]{BCZ} test whether a given solution
$A_1^2-DB_1^2=1$, $\deg A_1=n$, is an $r$th power up to signs.
For $r\mid n$, $n/r\ge d_0$, the test uses a partition into $2r$
blocks for the monodromy of $A_1^2$. If a fundamental lower solution
is known, one can apply that test to its pullback after removing the
square factor of the new radicand, subject to those degree conditions.
In the two-pole case this measures divisibility of the pulled-back
generator modulo constants. Our criterion uses the substitution and
the lower field directly, in arbitrary degree. For the related passage
from blocks to a dihedral quotient in the Pell setting see
\cite[Section 7]{BCZ}.

The recognition of polynomials with cyclic or dihedral monodromy is
classical. See Bilu \cite[Theorem 3.8]{Bi} for the dihedral case and
Zieve and M\"uller \cite[Lemma 3.6]{R} for both cases. We include the
branch count because the descent initially gives only a \emph{normal}
cyclic group of translations in the monodromy of an outer factor.
It is important here to allow composite orders.

\section{Proof of Theorem~\ref{main}}\label{sec:proof}

\subsection{Orders and a single valuation}
For any place $Q$ of $F$ above $P_i$,
\[
 m\le m(-\ord_Q T)=-\ord_Q S=e(Q/P_i)\le [F:K]\le m .
\]
Consequently $[F:K]=m$, $K$ and $E$ are linearly disjoint over $k$,
and there is a unique $Q_i$ above each $P_i$. These are the $d$
simple poles of $T$. The free $\C[S]$-basis $1,T,\ldots,T^{m-1}$
of $\C[T]$ remains independent over $K$. This embeds $A$ in $F$.

For $0\ne u=\sum_{j=0}^{m-1}T^j u_j\in A$, $u_j\in A_0$, the
nonzero terms have distinct orders modulo $m$ at each $Q_i$. With
$\lambda_i=-\ord_{P_i}$ we obtain, for each $j$ with $u_j\ne0$,
\begin{align*}
 \deg_T N_{F/E}u
 &=\sum_i\max_{u_l\ne0}\{l+m\lambda_i(u_l)\}\\
 &\ge dj+m\deg_S N_{K/k}u_j\ge dj .
\end{align*}
Indeed the residue degrees are one, and both norms are nonzero
polynomials by integrality. For a unit the left side is zero.
Applying this also to the inverse gives $A^\times=A_0^\times$.
Finite valuations give $B^\times\cap K=B_0^\times$, proving
\eqref{seq}.

For $v\in B^\times$, the pullback of the divisor of $N_{F/K}v$ equals
$m\operatorname{div}(v)$ by total ramification and residue degree one
at the poles. Thus $v^m/N_{F/K}v$ is constant and $v^m\in B_0^\times$.
At any fixed pole $Q$ upstairs the map $[v]\mapsto\ord_Q(v)\bmod m$
is well defined by total ramification. It is injective. Indeed,
if $Q=Q_i$ and $m\mid\ord_Q v$, then
$\ord_{P_i}(v^m)=\ord_Q v$ is divisible by $m$.
The polynomial $X_1^m-v^m$ splits over the lower completion
$\C((t))$ by extraction of a power series unit root. Hence $K(v)/K$ has local
degree one there, which equals its global degree by total ramification.
This proves cyclicity.

For comparison, the basis expansion gives $A^\times\cap K=A_0^\times$.
For $v\in A^\times$ the norm argument thus gives $v^m\in A_0^\times$
independently of the degree bound. The finite \'etale cover extracting
an $m$th root of this unit has a section on the original fiber product.
Surjectivity on fundamental groups in \cite[Proposition 37]{Ko}
makes the monodromy downstairs fix the same root. The resulting
degree-one component gives a section downstairs as well, recovering
the order assertion since the roots differ by constants.

Suppose $q>1$ divides $h$ and choose a class $[v]$ of order $q$.
Then $L=K(v)$ is the splitting field of $X_1^q-v^q$ over $K$.
Its Galois group embeds in $\mu_q$ via $\sigma\mapsto\sigma(v)/v$.
An image of order $t<q$ would fix $v^t$, contrary to
$B^\times\cap K=B_0^\times$. Thus $L/K$ is cyclic of degree $q$.

\subsection{Descent of the partition}
Take a finite Galois closure $\Omega/k$ containing $F$ with group $G$.
Let $G$ act by postcomposition on $\operatorname{Hom}_k(E,\Omega)$.
On restriction to $J=\operatorname{Gal}(\Omega/K)$, disjointness
identifies this set equivariantly with $\operatorname{Hom}_K(F,\Omega)$ since
each embedding extends uniquely while fixing $K$. Thus $J$ acts
transitively. Grouping the extensions by their restrictions to $L$
gives $q$ blocks on which $J$ acts through the regular action of
$\operatorname{Gal}(L/K)$. An inertia generator $\tau$ at infinity
is an $m$-cycle since the polynomial map has a single totally ramified
pole. It lies in the core $J_0=\bigcap_{\sigma\in G}\sigma J\sigma^{-1}$
because $S$ has only simple poles in $K$. Indeed inertia acts
trivially on all embeddings of $K$, whose stabilizers are exactly
the conjugates of $J$. These inertia statements also follow by
continuing local parameters, one cycle for each point with length
its ramification index.

Every $G$-translate of the partition is $J_0$-invariant, hence
$\tau$-invariant. On $\Z/m$ under translations, the block of zero
is a subgroup (translation by any member preserves it). There is
only one such partition into $q$ blocks, namely the cosets of
$q\Z/m\Z$ (compare Ritt \cite[pp.~55--56]{Ri}). Thus $G$ preserves the
partition. Let $H$ stabilize the block of the inclusion $E\hookrightarrow\Omega$.
It contains $\operatorname{Gal}(\Omega/E)$, and
$H\cap J=\operatorname{Gal}(\Omega/L)$. Therefore
$M=\Omega^H\subset E$, $[M:k]=q$, $KM=L$. By L\"uroth's theorem
$M$ is rational. The sole point above infinity gives a coordinate
$Z$ with one simple pole there. Consequently $Z$ is a polynomial in
$T$ and $S=\Phi(Z)$ for a polynomial of degree $q$.

The image of $J_0$ on blocks contains the $q$-cycle from $\tau$, so
equals the translation image of $J$. Being normal in the image of
$G$, it forces every block permutation from $G$ to be affine
$x\mapsto ax+b$ on $\Z/q$, with $a$ a unit. Indeed conjugation sends
translation by one to translation by some generator $a$.

\subsection{Finite branch values of the outer factor}
The action on blocks is the monodromy of $\Phi$, since its sheets
are the embeddings of $M$.
Choose a standard ordered system of loops based at one regular
value, one around each finite branch value of $\Phi$, with product
inverse to a loop about infinity. Their permutations therefore have
product a generating translation, which we label $x\mapsto x+1$.
The sum of their indices, with index $q$ minus the number of cycles, is
$q-1$ by counting zeros of $\Phi'$. A permutation moving $r$ points
has index at least $r/2$, with equality only for disjoint transpositions
on those points.

For odd $q$ each nonidentity affine permutation fixes at most $q/3$
points by solving its linear fixed point congruence. For even $q$ at
least one translation term is odd by reduction of the product modulo
two, so that permutation has no fixed point. Each other nonidentity
permutation fixes at most $q/2$ points. Three branch values would
therefore cost at least $q$ in either case.

One finite branch value forces a totally ramified fiber, so after
translation $S=a+cZ^q$. This includes all cases with $q=2$.
With two values the multipliers are $a,a^{-1}$ modulo $q$. Put
$f=\gcd(a-1,q)$. Each permutation has zero or $f$ fixed points.
If neither had a fixed point their indices would sum to at least $q$.
Thus $f<q$, since for $f=q$ both would be nonidentity translations.
For $f=1$ both fix exactly one point and the index bound is sharp
for each. For $f>1$ a permutation having a fixed point reduces to
the identity modulo $f$. The other reduces to translation by one,
so its cycles have length divisible by $f$. Thus
\[
 q-1\ge q-q/f+(q-f)/2,\qquad (f-2)(q-f)\le0 .
\]
This forces $f=2$ and equality throughout. In either case both
permutations are involutions. Each inverts their product under
conjugation, hence has multiplier $-1$. They generate the dihedral
group of order $2q$, since $q>2$ and finite loops generate monodromy.

The inverse image in $G$ of the translation subgroup contains $J$
and has index two. Its quadratic fixed field lies in $K$. Each
finite branch loop maps to the nonidentity coset, whereas inertia
at infinity maps to the identity coset. Thus the quadratic field
ramifies exactly at the two finite values, written $b\pm c$.
All other inertia groups act trivially on this quotient, even if
they have nontrivial image elsewhere in $\Omega$. This quadratic field equals
$k(\sqrt{s^2-1})$, $s=(S-b)/c$, since odd valuations determine
square classes over $\C(S)$. In the two fibers there are altogether two unramified
points and all other local degrees are two. Send the unramified
points to $\pm1$ by changing the source coordinate. The polynomial
$D=(\Phi-b)/c$ in that coordinate satisfies
\[
 D^2-1=(Z^2-1)(D')^2/q^2
\]
by matching zeros and leading terms. Differentiating gives
$(Z^2-1)D''+ZD'-q^2D=0$. The operator has diagonal $j^2-q^2$ on
monomials of degrees $0\le j\le q$, giving a one-dimensional kernel
spanned by $T_q$, as follows also by differentiating its defining
identity. The square identity fixes the scalar up to sign, absorbed
into $c$.

\subsection{Global conditions and constructions}
In the power case $Z$ and $v$ generate $L/K$ and transform by
faithful characters of $\operatorname{Gal}(L/K)$, since
$Z^q=(S-a)/c$ and $v^q\in K$. Replacing $v$ by a power coprime to $q$ makes
the characters equal, hence $g=Z/v\in K^\times$. Taking finite
divisors of $S-a=cg^q v^q$ proves the condition, whose degrees give
$q\mid d$. Conversely $Z/g$ has $q$th power in $B_0^\times$, so is
a normalized unit by finite valuations. Its class has exact order $q$ because
$[K(Z):K]=q$ by disjointness.

In the Chebyshev case take $\eta^2=s^2-1$ in $K$, and put
$R=T_q'(Z)/q$. Then
\[
 v=Z+\eta/R,\quad v^{-1}=Z-\eta/R,\qquad v^q=s+\eta.
\]
Indeed $\eta^2=(Z^2-1)R^2$, and the difference identity
$(v^q-v^{-q})/(v-v^{-1})=R$ follows by differentiation.
Both $s+\eta$ and its inverse $s-\eta$ are integral. This proves
unit status even at zeros of $R$. Since $Z=(v+v^{-1})/2$ the degree
argument again gives exact order $q$. The quadratic subfield forces
$2\mid d$. This proves Theorem~\ref{main}.

\section{Possible indices and examples}\label{sec:range}

\subsection{Compatibility at different orders}
The tests have a useful consistency check. If $h>1$, choose the
outer polynomial of degree $h$ supplied above. The successful outer
decompositions for divisors $q>1$ of $h$ come from this decomposition,
up to an affine change of the inner coordinate. For the corresponding
classical statements see \cite[Corollary 2.9, part (2.9.3), and Lemma 3.8]{R},
allowing for the affine normalization of Chebyshev polynomials.
For a fixed $a$ in the power test the auxiliary $g$ is determined
only up to $B_0^\times$, since two such functions have the same
finite divisor. For uniqueness of the decomposition, any degree
$q$ outer factor gives the unique $q$-block partition preserved by
inertia, so its intermediate field is unique. Two polynomial
coordinates generating this field differ by a degree-one rational
map fixing infinity. For a power use $Z^{h/q}$ as inner coordinate
and replace $g$ by $g^{h/q}$. For a Chebyshev factor use
$T_{h/q}(Z)$ and $T_q\circ T_{h/q}=T_h$. For $q>2$ the two types
cannot coincide since their numbers of finite branch values differ.
When $h$ is even in the Chebyshev case, the order-two test really is
the power test, since for $s=T_h(Z)$ we have
\[
 S-(b-c)=2cT_{h/2}(Z)^2,\qquad
 (s+\eta+1)^2=2(s+1)(s+\eta).
\]
Since $s+\eta$ is a finite unit, $g=s+\eta+1$ gives exactly the
required finite divisor. No square root of $s+1$ in $K$ is required.

\subsection{Varying the substitution}
For $a\in\C$ set
\[
 D_a=\operatorname{div}_{\rm fin}(S-a),\qquad
 g_a=\gcd_{Q\mid a}e(Q/a),\qquad
 t_a=\ord_{\Pic(X^\circ)}[D_a/g_a].
\]
The last integer divides $g_a$ because $D_a$ is principal on
$X^\circ$. Only finitely many $g_a$ differ from one.

\begin{corollary}\label{range}
For fixed $K/k$, let $P$ vary over all nonconstant polynomials.
If $K$ contains a quadratic extension of $k$ branched at exactly
two finite values and nowhere else, every positive integer occurs
as $h$. Otherwise the possible $h$ are exactly
\[
 \bigcup_{a\in\C}\{q\ge1:q\mid g_a/t_a\}.
\]
In particular in the latter case $h\mid\gcd(d,m)$ for each $P$.
\end{corollary}
\begin{proof}
Such a quadratic extension is $k(\sqrt{s^2-1})$ for an affine
coordinate $s=(S-b)/c$. Take $P=b+cT_q(T)$ to obtain $h=q$
for $q\ge3$, and use the preceding square identity for $q=2$.
An affine $P$ gives $h=1$.

In the absence of such a quadratic subfield only (P) is available
for a nontrivial index.
The divisor $D_a/q$ is integral precisely for $q\mid g_a$, and
then it is principal on $X^\circ$ precisely for
$t_a\mid g_a/q$. Apply this with $q=h$ if $h>1$. Conversely for
any divisor $q>1$ of $g_a/t_a$, take $P=a+T^q$, so $q\mid h\mid q$.
\end{proof}

In (C) both $g_{b+c}$ and $g_{b-c}$ must be even, by taking
valuations of $s^2-1$. Thus if every $g_a=1$, then $h=1$.
On a rational curve $X$ the local requirements suffice for the lower-field
conditions in both tests. A divisor can be made degree zero using a
pole of $S$, and a rational function with even divisor is a square.
The next examples show the role of positive genus.

\begin{example}[Two failures of purely local tests]
On $y^2=x^3-2$ take $S=1/(x-3)$. Its simple poles are
$P_0=(3,5)$ and $-P_0$. The zero divisor is twice the origin $O$.
For the substitution $S=T^2$ the local multiplicities qualify, but
a function with finite divisor $O$ would give the principal divisor
$O-aP_0-(1-a)(-P_0)$ for an integer $a$. The elliptic curve group
law would force $(2a-1)P_0=O$. In fact $2P_0$ has $x$-coordinate
$129/100$, so the Lutz--Nagell theorem \cite{P} excludes torsion.
Thus $h=1$. In fact the difference of the two poles is nontorsion,
so $B_0^\times=\C^\times$ and $v^m\in B_0^\times$ rules out any gain.

On the same curve take two distinct finite branch values $b\pm c$
of $S$ and use $P=b+cT_3(T)$. Both fibers are doubled. Yet the
quadratic extension $K/k$ has four branch values (the three roots
of $x^3=2$ and infinity in the $x$-coordinate). It cannot equal
the field branched at only the selected two. They are the only
possible critical values of this cubic, and $3\nmid d$. Again $h=1$.
\end{example}

\paragraph{Two examples with nontrivial gain.}
Let $K=\C(x)$, $S=x^3/(x^3-1)$ and $P=T^6$. The lower extension
is cyclic of degree three, with three simple poles of $S$.
The function $g=x/(x-1)$ has finite divisor $[0]$, giving
$h=3$ by (P) and Corollary~\ref{range}, since $d$ is odd. Directly,
$(T^2/g)^3=S/g^3$ is a lower unit and $[K(T^2):K]=3$.
A representative of a class of order two would have valuation
congruent to three
modulo six at each of the three poles by the injection above,
contradicting the zero sum of the orders.

Now take $K=k(\sqrt{S^2-1})$ and $P=T_6(T^2)$.
At $T=0$ the fiber of $-1$ has local degree four, and at
$T^2=\sqrt3/2$ it has local degree two, by
$T_6(Z)+1=2T_3(Z)^2$. Thus the map is not Galois.
Writing $Y^2=T^4-1$ gives $F=\C(T,Y)$, since the Chebyshev
identity gives $\sqrt{S^2-1}=Y T_6'(T^2)/6$ with a suitable sign.
The lower group modulo constants is generated by
$S+\sqrt{S^2-1}=(T^2+Y)^6$, a Laurent coordinate downstairs.
The double cover with four simple branch points has genus one.
The unit $T^2+Y$ has orders $\pm2$ at the two poles of $T$,
and order one would give a function of degree one on this curve.
Thus it generates the upper unit group modulo constants and $h=6$.

\subsection{Two boundary cases}

\begin{example}[One simple pole does not suffice]
Let $K=\C(X_1)$, $S=X_1^2+X_1^{-1}$,
$A_0=\C[X_1,X_1^{-1}]$ and $P=T^2$. This is an order since
$X_1^3-SX_1+1=0$ and $X_1^{-1}=S-X_1^2$. The simple pole at zero
still gives $[F:K]=2$, but the pole at infinity is double. Now
$(T-X_1)(T+X_1)=X_1^{-1}$ gives a unit of $A$.
At the two branches $T\sim\pm X_1$ above $X_1=\infty$, the orders
of $T-X_1$ are $2$ and $-1$. Functions in $K^\times$ have equal
orders there. Thus no positive power of this unit descends.
\end{example}

\begin{example}[A nonsplit sequence]
Write $K=\C(t)$, $S=(t+t^{-1})/2$ and
$A_0=\C[S,S(t-t^{-1})]$. Its second generator has square
$4S^2(S^2-1)$ and recovers $t$ over $k$. Then
$B_0=\C[t,t^{-1}]$.
Every element of $A_0$ has equal values at $t=i$ and $t=-i$,
so its units have even exponent in $t$. Conversely
$t^{\pm2}=2S^2-1\pm S(t-t^{-1})$ belong to $A_0$.
For $P=T_2(T)$ write $T=(w+w^{-1})/2$ and $t=w^2$.
Indeed $w=(t+1)/(2T)$, so $F=\C(w)$ and $B=\C[w,w^{-1}]$.
The three groups in \eqref{seq} are cyclic of orders $2,4,2$,
respectively. In particular \eqref{seq} need not split.
\end{example}

\section{Quadratic covers and a nodal pullback}\label{sec:node}

Let $Y^2=D(S)$ with $D$ squarefree of degree $2g+2$, $g\ge1$.
Take $A_0=B_0=\C[S,Y]$. Let $\delta=[P_2-P_1]$ have finite
order $N$ in $\Pic^0(X)$. At a zero $a$ of $D$ let $Q_a$ be
the ramification point and put $z_a=[Q_a-P_1]$. The divisor of
$S-a$ gives $2z_a=\delta$.

For a nodal affine curve with two points at infinity and unit rank
one, Bertrand \cite[Proposition 1(iv) and Remark 1]{Be} identifies
the unit index with the ratio of the orders in the generalized and
ordinary Jacobians. The following calculation determines the index
from a point on the \emph{lower} smooth curve. It applies in
particular to the quartic model of Koll\'ar \cite[(28.5)]{Ko}.

\begin{proposition}\label{node}
For any $P$, the new difference at infinity has order $mN/h$,
and $h=2$ exactly when $P-a=cZ^2$ for some zero $a$ of
$D$ with $z_a\in\langle\delta\rangle$. Otherwise $h=1$.
For $S=a+T^2$ with $D(a)=0$ the order of the new difference at
infinity on the normalization is
\[
 N_{\rm new}=\ord(z_a)=2N/h .
\]
If $N$ is even no branch value qualifies. If $N$ is odd at most
one qualifies, and for $g=1$ exactly one qualifies.
\end{proposition}
\begin{proof}
The lower quadratic field has at least four branch values, excluding
(C). In (P) necessarily $q=2$. Dividing the finite zero divisor
by two requires a branch value $a$, and $[Q_a]$ can be completed
to a principal divisor by adding multiples of $P_1,P_2$ exactly
when $z_a\in\langle\delta\rangle$.

On each smooth curve a unit modulo constants is determined by
its order at one of the two points at infinity. The positive generator
of the image is the order of their difference, when finite. The
lower generator pulls back with order $mN$. By the definition of
$h$, the new positive generator is therefore $mN/h$.

For $P=a+T^2$ the point $T=Y=0$ is a node. Writing
$D(S)=(S-a)D_1(S)$ gives the normalization
$W^2=D_1(a+T^2)$, $W=Y/T$, with squarefree right-hand side.
The units of the nodal order are all pullbacks by Theorem~\ref{main}.
In this case the two orders being compared are $2N$ and $2N/h$.

One can check the new order directly. Write $\pi$ for the normalized
double cover and $R_i$ for the point over $P_i$. Since
$\operatorname{div}(T)=\pi^*Q_a-R_1-R_2$, one has
$\pi^*z_a=[R_2-R_1]$. Pullback is injective on $\Pic^0(X)$.
Indeed if $\pi^*D'=\operatorname{div}(f)$, the involution sends
$f$ to $\pm f$. The minus sign would give $f=T f_0$ for $f_0\in K$,
of odd order at $R_1$, whereas the pullback has even order.
Thus $f$ descends and $D'$ is principal. This proves
$N_{\rm new}=\ord(z_a)$.

In $\langle\delta\rangle$, the equation $2z=\delta$ is insoluble
for even $N$ and has one solution for odd $N$. The classes $z_a$
are distinct, since $X$ has no degree-one function. In genus one
there are four such classes, exhausting the four halves of $\delta$.
\end{proof}

\paragraph{Tests with a nonconstant lower unit.}
Let $V^2=1-U^3$ and $S=1/U$, so that $Y=S^2V$
gives $Y^2=S(S^3-1)$. With origin $O$ at infinity in the
$(U,V)$-model, the poles $P_\pm=(0,\pm1)$ are opposite points
of exact order three by the divisors of $U$ and $V-1$ computed
below. Thus $N=3$ and there is already a nonconstant lower unit.
Above zero the point $O$ passes the test. Above one, $(1,0)$ has
order two and fails it. Applying the same calculation after a
translation gives $(h,N_{\rm new})=(2,3)$ for $T^2$ and $(1,6)$
for $1+T^2$. The substitution $P=(1+T_3(T))/2$ has $h=1$ here. Both selected
fibers are doubled, but the lower quadratic field has four branch
values and $3\nmid d$.

For a polynomial check, the lower unit $2S^3-1+2SY$ has norm one
and pole order three. For $a=0$ it becomes $(T^3+W)^2$ with
$W^2=T^6-1$. For $a=1$ we have
\[
 W^2=T^6+4T^4+6T^2+3=(T^3+2T)^2+2T^2+3.
\]
On either smooth sextic, a nonconstant unit $A_1+B_1W$ has pole
order $\deg A_1=3+\deg B_1$ by its constant norm. Order three
in the second example would make $B_1$ constant and the monic
choice of $\pm A_1/B_1$ equal to $T^3+2T$ by coefficient comparison.
The nonconstant remainder rules this out. Thus the least orders
are three and six, since both divide six. For an even-order example
take $D=(S+1)^4-1$. The unit $(S+1)^2+Y$ and positive genus give
$N=2$, so $a=0$ gives $N_{\rm new}=4$.

\section{Two cubic families}\label{sec:cubic}

For odd $d$ there is no quadratic subfield over $k$, so $h$ divides
$\gcd(d,m)$. When $d=3$, the only possible values of $h$ are $1,3$.
For $h=1$ it suffices that no finite fiber be totally ramified,
since then every $g_a=1$. A monic integral
cubic generator with squarefree discriminant ensures this condition because
total ramification forces all three values of the generator to agree
in that fiber, and a triple root makes the discriminant vanish to
order at least two, as seen from $-4p^3-27r^2$ for a depressed cubic
$Z^3+pZ+r$ with $p,r$ both vanishing there.

Here are two applications with different absolute indices. In each
case let $f(Z)=1+Z(Z-x)(Z-y)$ with $x,y\in\C[S]$, let $\beta$ be
a root and set $K=k(\beta)$ and $A_0=\C[S,\beta]$.
Write $I(P)=[B^\times:A^\times]$ after $S=P(T)$, including degree
one by the evident identification.

\begin{theorem}\label{cubics}
For every $P\in\C[T]\setminus\C$, the following choices give
\[
\begin{array}{lll}
 x=S,& y=S^4/256+S/2,& I(P)=8,\\
 x=1-S^2,& y=x-Q^4+2QR,& I(P)=2,
\end{array}
\]
where in the second line $Q=\sqrt2\,U_{j-1}(S)$,
$R=\sqrt2\,T_j(S)$ and $j\ge3$ is an integer.
In both cases $h=1$ and $B^\times/A^\times$ is cyclic.
Generators are $V-1$ in the elliptic model below and $w$ with
$w^2=-\beta$ in the second family, respectively.
\end{theorem}

\subsection{The common order calculation}
For the order-unit basis in this cubic setting see
Ziegler \cite[Proposition 4]{Zi} and the alternative proof in
\cite[Lemma 3]{Ch0}. We include a three-center version
of the proof of Chen \cite[Lemmas 2.1--2.2 and Proposition 2.3]{Ch}
to specify the lattice against which the normalization is measured.
Put $a=\deg x$, $b=\deg y$, so
$0<a<b$. At a center $c_i$ among $0,x,y$ substitute
$Z=c_i+v/\Delta_i$ with $\Delta_i=\prod_{k\ne i}(c_i-c_k)$.
This gives
\[
 1+v\prod_{k\ne i}\left(1+\frac{v}{\Delta_i(c_i-c_k)}\right)=0.
\]
The reduction at infinity is $1+v$, giving three simple Laurent
lifts $\beta_i$ with $\deg(\beta_i-c_i)=-\deg\Delta_i$ and
$\deg(\beta_i-\beta_k)=\deg(c_i-c_k)$ for $i\ne k$. A rational root
would be polynomial and all three of its differences from the
centers would be constant units, which is impossible. Hence $f$
is irreducible and $S$ has three simple poles in $K$.
In the lattice of degree-zero divisors on the three points over
infinity, using the first two orders as coordinates, the columns
for $\beta,\beta-x$ form the matrix
\[
 M=\begin{pmatrix}a+b&-a\\-a&a+b\end{pmatrix}.
\]
They are a basis for the divisors of order units. Indeed the three
natural units have order vectors the columns of the Laplacian $L$
given by $L_{ik}=-w_{ik}$ for $i\ne k$ and $L_{ii}=\sum_k w_{ik}$,
where $w_{ik}=\deg(c_i-c_k)$ for $i\ne k$ and $w_{ii}=0$.
For the vector of Laurent degrees of an order unit write $-Lz$,
possible because its norm is constant. Pin one coordinate to zero
and choose an integral vector $p$ minimizing $(z-p)^tL(z-p)$
on this slice. The form is positive definite there. Dividing by the
corresponding product leaves degrees $v=-L(z-p)$ with
$|v_i|\le\sum_k w_{ik}/2$, by varying one exponent by one
and repinning by a constant shift.
Represent the remaining unit by $H(\beta)$ with
$H\in\C[S][Z]$, $\deg_Z H\le2$. Its quadratic coefficient is
\[
 \sum_i\frac{H(\beta_i)}{\prod_{k\ne i}(\beta_i-\beta_k)} .
\]
Every summand has Laurent degree $v_i-L_{ii}<0$. A polynomial
of negative degree must vanish. For a linear representative, choose a negative coordinate $i$
(or any $i$ if $v=0$) and a second index $k$ with $v_k<w_{ik}$.
Such a $k$ exists since $\sum_{k\ne i}v_k=-v_i<\sum_{k\ne i}w_{ik}$.
Two-point interpolation gives the same contradiction. Thus the
remaining representative is in $\C[S]$ and its cube is a nonzero
constant by the norm. Since $\det M=b(2a+b)>0$, the first two units are independent
modulo constants. Their product with the third is $-1$, proving the
basis assertion.

\subsection{The first family}
On the smooth elliptic curve $V^2=1-U^3$ take
\[
 S=4V/U,\qquad \beta=-(V-1)^2/U.
\]
Then $\beta-S=-(V+1)^2/U$, $\beta-y=-U^{-4}$, and
$U^3+(S^2/16)U^2-1=0$. These identities and degree three identify
$K=\C(U,V)$. The latter monic cubic has discriminant $S^6/1024-27$,
which is squarefree. The points over infinity are $P_\pm=(0,\pm1)$
and the origin $O$ at infinity of the elliptic curve. The divisors
of $U$ and $V-1$ are $P_++P_--2O$ and $3P_+-3O$. Since a genus-one
curve has no function of degree one, the subgroup of the degree-zero
class group generated by $P_\pm-O$ has order three. The full lattice
of principal divisors supported there thus has index three in the
degree-zero lattice. The displayed matrix has determinant $24$.
Consequently the absolute index is $24/3=8$. More explicitly,
$U,V-1$ have divisor columns $(1,1),(3,0)$ and hence generate
the full principal lattice. In this basis the order units have
columns $(-1,2),(5,-2)$ by $(V-1)(V+1)=-U^3$. The first relation
eliminates $U$ in the quotient, leaving $V-1$ of order eight.
As $h=1$, the inclusion in \eqref{seq} is an isomorphism onto the
middle term after every substitution.

\subsection{The second family}
Now $a=2$, $b=4j-4$. Since $R^2+xQ^2=2$, direct multiplication gives
\[
 g(Z)g(-Z)=f(-Z^2),\qquad
 g(Z)=Z^3-Q^2Z^2+(x+QR)Z-1.
\]
Choosing $w$ with $w^2=-\beta$ and $g(w)=0$ gives $k(w)=K$ by
degree, and $w$ is an integral unit. There is a short test for
absence of total ramification. A triple root $\zeta$ of $g$ at a
finite parameter would require
\[
 \zeta^3=1,\qquad Q^2=3\zeta,\qquad x+QR=3\zeta^2 .
\]
Eliminating $R$ gives $x^2+3\zeta^2x+3\zeta=0$. Thus $x$ and
then $S$ at that parameter are algebraic integers. But
$Q^2=2U_{j-1}(S)^2=3\zeta$ would make $3/2$ an algebraic
integer, since $U_{j-1}\in\Z[S]$ and $\zeta$ is a unit. This proves invariance of the
index without a squarefreeness calculation.

\paragraph{Lifting a relation modulo a prime.}
We compute the initial index. Put
$\Lambda=A_0^\times/\C^\times$ and $\Gamma=B_0^\times/\C^\times$,
written additively. Both inject by divisors into $\Z^2$, with
$\Lambda$ represented by the matrix $M$. Thus
$[\Gamma:\Lambda]\mid b(b+4)$. For every prime $p$ the map
\[
 (\Gamma/\Lambda)[p]\longrightarrow\Lambda/p\Lambda,\qquad
 z+\Lambda\longmapsto pz+p\Lambda
\]
is injective since $\Gamma$ is torsion free. Its image lies in
the kernel of the matrix modulo $p$. If an odd prime $p$ divides
the index, this image is nonzero. The matrix is nonzero modulo $p$
and singular, so the image is the entire kernel line. For any integral vector $e$ reducing to a generator of this line,
choose $z$ with $pz=e+p\lambda$ in the order basis, $\lambda\in\Lambda$.
Then $p(z-\lambda)=e$. Absorbing a constant into a $p$th root over
$\C$ gives an actual root of the prescribed monomial.

\paragraph{Odd primes dividing $b+4$.}
Suppose an odd prime $p$ dividing the index divides $b+4$. The
generator $(1,-1)$ therefore gives a unit $r$ in $B_0$ with
$r^p=\beta/(\beta-x)$. On the branch near $y$ arrange
$r\to1$ by a $p$th root of unity. Since $r^p-1=x/(\beta-x)$
and $(r^p-1)/(r-1)\to p$, we have $\deg(r-1)=2-b$ there. On
the other two branches $r$ has degrees $\pm(b+4)/p$. Hence
$\deg N_{K/k}(r-1)=2-b+(b+4)/p\le(10-2b)/3<0$, impossible for a nonzero polynomial.

\paragraph{Odd primes dividing $b$.}
If an odd prime $p$ dividing the index divides $b$, take the kernel generator $(-1,-1)$. This gives
$r^p=y-\beta$ since $\beta(\beta-x)=1/(y-\beta)$.
Write $\ell=b/p$, a multiple of four. The three conjugates have
degrees $\ell,\ell,-2\ell$ in center order. Choose $p$th roots
of unity $\alpha,\gamma$ with $\alpha\gamma=1$ so the first two
conjugates divided by these phases have the same leading term.
Their leading ratio is a $p$th root of unity, and squaring on
this group is bijective for odd $p$. The difference of the
normalized $p$th powers has degree two. The complementary factor
after division by the difference has leading coefficient $p$
times the common leading coefficient to the power $p-1$. Hence
\[
 \deg(r_0/\alpha-r_1/\gamma)=2+\ell-b.
\]
Since $-1\notin\mu_p$, we have $\alpha+\gamma\ne0$.
Put $v=\operatorname{Tr}(r)/(\alpha+\gamma)$, a polynomial of degree
$\ell$, and $u=\max(2+\ell-b,-2\ell)$. Thus
$r_0=\alpha v+O(S^u)$ and $r_1=\gamma v+O(S^u)$.
As $u+\ell\le2-\ell<0$, the integral second elementary function
differs from $v^2$ by a polynomial of negative degree and equals it.
Since $r^p$ generates $K$, the minimal polynomial of $r$ is
$Z(Z-\alpha v)(Z-\gamma v)-C$ with $C=N_{K/k}r\in\C^\times$.
Equal phases would give $\ell+2u<0$ for
an upper bound on the degree of the product at $r_0$.
For distinct phases the equations at $r_0,r_1$ give
\[
 v^2(r_0/\alpha-v)\to\frac{C}{\alpha^2(\alpha-\gamma)},\qquad
 v^2(r_1/\gamma-v)\to\frac{C}{\gamma^2(\gamma-\alpha)} .
\]
The limits differ since otherwise $\alpha/\gamma$ would have order
four. Thus $2+\ell-b=-2\ell$, or $2=(p-3)\ell$, impossible since
$4\mid\ell$.

\paragraph{The remaining square test.}
The original index is now a power of two. Since $w^2=-\beta$ and
$\beta$ is a basis element modulo constants, adjoining $w$ enlarges
the lattice by exactly two. If the enlarged lattice generated by
$w,\beta-x$ is still proper, apply the same injection with $p=2$
to this lattice. One of $w,w(\beta-x),\beta-x$ must be a square
in $K$. On the branch near $x$ the orders of $w$ and $\beta-x$ are $-1$ and
$b+2$ respectively, excluding the first two. Since $-1$ is a
square, it remains to consider $v^2=x-\beta$. Write its minimal polynomial
as $Z^3-d_2 Z^2+d_1 Z-\sigma$, with $\sigma=\pm1$.
Its Laurent degrees $1,1-2j,2j-2$ give
$\deg d_2=2j-2$ and $\deg d_1=2j-1$ by the unique leading terms
in the trace and pair sum. Here $k(v)=K$ and $\sigma^2=f(x)=1$.
Squaring conjugates gives
\[
 d_2^2-2d_1=x+Q^4-2QR,\qquad
 d_1^2-2\sigma d_2=x(Q^4-2QR).
\]
The first equation gives $d_2=\epsilon Q^2+r$ with
$\epsilon=\pm1$, $\deg r\le1$, by factoring $d_2^2-Q^4$.
Writing $D=d_1/Q^2$ we obtain
\[
 D=\epsilon r+R/Q+(r^2-x)/(2Q^2),\qquad
 D^2=x-2xR/Q^3+2\sigma d_2/Q^4.
\]
The last term of the first equation has degree at most $4-2j$.
The two corrections to $x$ in the second have degrees at most
$5-2j$ and $-2j+2$. These are negative already for $j=3$.
Here $R/Q=S-1/(2S)+O(S^{-3})$ by $R^2+xQ^2=2$ and the leading
coefficients. Hence $D=cS+d_0-1/(2S)+O(S^{-2})$ and
$D^2=1-S^2+O(S^{-1})$. Comparing coefficients forces $c^2=-1$,
$d_0=0$ and $-c=1$, a contradiction. The enlarged lattice is therefore $\Gamma$.
The class of $w$ generates the quotient of order two and remains a
generator by \eqref{seq}. This proves Theorem~\ref{cubics}.\hfill$\square$

\subsection{Range of the Pell parametrization}
More generally take $P\in\C[T]\setminus\C$, $x=1-P^2$ and polynomial solutions
$R^2+xQ^2=2$ with $2\deg Q>\deg x$. In the quadratic domain
$\C[T,D]/(D^2-P^2+1)$ (a square $P^2-1=H^2$ would force
$P\pm H$ to be constants),
a norm-one polynomial element $a+bD$ with $b\ne0$ satisfies
$\deg a=\deg P+\deg b$. At the embedding $D\sim P$ one of the
element and its inverse has positive degree at least $\deg P$.
Since $P+D$ has degree $\deg P$, division by a suitable integral
power leaves degree in $[0,\deg P)$, hence only $\pm1$.
Apply this to $(R+QD)/\sqrt2$. Expanding powers gives the two
Chebyshev polynomials in Theorem~\ref{cubics} up to signs with
argument $P$ and $j$ the absolute value of the exponent.
Here $\deg Q=(j-1)\deg P$, so $j\ge3$. Replacing $P$ by $-P$ if necessary
changes the sign of $QR$ but leaves $x,Q^4$ fixed. Thus the second
index applies throughout this parametrization. The assumption
$x=1-P^2$ restricts this conclusion to the indicated family.
We make no estimate for exceptional scalings of general Pell data.

\paragraph{Use of AI tools.}
The manuscript was primarily generated and prepared with AI assistance.
Independent human verification of the mathematical arguments is not claimed.

\end{document}